\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{cite,enumitem,tikz,needspace}
\usepackage[hidelinks,pdfauthor={Qiyuan (Alex) Gu},
  pdftitle={A three-dimensional reversible cellular automaton that is not locally reversible}]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{thm-restate}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\Crefname{theorem}{Theorem}{Theorems}
\Crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{example}{Example}{Examples}
\Crefname{section}{Section}{Sections}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathcal F}
\newcommand{\Sl}{\mathcal R}
\newcommand{\M}{\mathcal M}
\newcommand{\nn}{\mathbf n}
\newcommand{\uu}{\mathbf u}
\newcommand{\vv}{\mathbf v}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Fix}{Fix}

\title{A three-dimensional reversible cellular automaton\\
that is not locally reversible}
\author{Qiyuan (Alex) Gu\thanks{University of Chicago, Chicago, IL, USA.
Email: \texttt{phoenix1203@uchicago.edu}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Toffoli and Margolus conjectured that every reversible cellular automaton can be built from finite invertible gates. Kari proved the conjecture in dimensions one and two. We construct a three-dimensional reversible cellular automaton for which no grouping of cells admits a decomposition into block permutations and partial shifts. The construction gives two planar shifts of finite type whose direct product is a full shift up to conjugacy. Each factor has the same number of periodic points on every rectangular torus as a full shift, yet one factor remains nonconjugate to a full shift after arbitrary grouping and multiplication by a full shift. We distinguish it by counting periodic configurations on a strip with prescribed boundary labels. A conjugacy would express these counts as products of two independent matrix traces over the rationals. A quaternion division algebra rules out such a factorization.
\end{abstract}

\section{Introduction}

Suppose that each site of a lattice carries a pair of symbols. One can apply a fixed permutation to the pair at every site, move the first symbols one unit to the right and the second symbols one unit to the left, and apply another permutation. To recover the initial configuration one simply undoes the three operations in reverse order. Can the reversibility of every cellular automaton be explained in this way?

A cellular automaton on a finite alphabet $A$ updates the configuration in $A^{\Z^d}$ by applying the same local rule at every site. It is \emph{reversible} if the global map is bijective and its inverse is also a cellular automaton. The existence of this inverse places no requirement of injectivity on the map from a neighbourhood to a single symbol. Toffoli and Margolus~\cite[Conjecture~8.1]{TM90} asked whether one can always realize a reversible update by a uniform arrangement of finite invertible gates, without introducing additional state variables.

In Kari's formulation~\cite{Kar96} one may first group the sites into rectangular blocks. On the resulting lattice a \emph{block permutation} applies a fixed permutation independently to the blocks of a periodic partition. A \emph{partial shift} identifies the alphabet with a product and translates each coordinate of the product by a fixed vector. A cellular automaton is \emph{locally reversible} if, for some grouping, one update on the entire configuration space is a finite composition of these two kinds of maps.

\begin{conjecture}[Toffoli--Margolus, in the form of Kari {\cite[Conjecture~5.3]{Kar96}}]\label{conj:tm}
Every reversible cellular automaton is locally reversible.
\end{conjecture}

Kari proved \Cref{conj:tm} in dimensions one and two~\cite{Kar96}. The question in higher dimensions appears as Problem~3 in his survey~\cite[p.~154]{Kar18}. In every dimension Durand-Lose~\cite{DL01} obtained a representation by block permutations with intermediate states in the enlarged alphabet $A\cup A^2$, restricting inputs and outputs to $A$. The distinction between the two representations is essential. We disprove \Cref{conj:tm} in dimension three.

\begin{restatable}{theorem}{mainCA}\label{thm:ca}
There is a reversible cellular automaton $F$ on $T^{\Z^3}$, for a finite alphabet $T$, such that no grouping into $a\times b\times c$ blocks makes $F$ a finite composition of block permutations and partial shifts. The neighbourhoods of $F$ and $F^{-1}$ can be taken to be
\[
 [-1,2]\times[-2,3]\times\{0,1\}
 \quad\text{and}\quad
 [-1,2]\times[-2,3]\times\{-1,0\},
\]
respectively, where the intervals consist of integers.
\end{restatable}

The example has a simple description if one regards a horizontal plane as a single site. Write $\F_T=T^{\Z^2}$ for the planar full shift. Suppose that two planar subshifts $X$ and $Y$ admit a conjugacy $\Phi\colon X\times Y\to\F_T$, i.e., a translation-equivariant bijection given in both directions by local rules. For each horizontal layer $w_z$ write $\Phi^{-1}(w_z)=(x_z,y_z)$ and put
\begin{equation}\label{eq:rule}
 (Fw)_z=\Phi(x_z,y_{z+1}).
\end{equation}
Thus one factor stays in place and the other moves down one layer. The inverse moves it back up. If $\Phi$ just pairs letters from two full shifts, this is an ordinary partial shift with one stationary coordinate.

Kari related local reversibility to direct factors of full shifts~\cite[Section~5]{Kar96}. For~\eqref{eq:rule} the relation can be seen by observing two overlapping horizontal slabs, one in the input and one in the output. One more copy of $X$ than of $Y$ occurs among the observed data. Pairing off the other copies leaves $X$ times a full shift. On the other hand, a decomposition into invertible gates would make these data, after suitable grouping, conjugate to a full shift. We give the argument in \Cref{sec:ca}.

Write $X^{[a,b]}$ for the subshift obtained by grouping $a\times b$ rectangles, and let $\Fix_{m,n}(X)$ be the set of configurations fixed by translation by both $(m,0)$ and $(0,n)$. Our second result supplies the two factors in~\eqref{eq:rule}.

\begin{restatable}{theorem}{mainFactors}\label{thm:factors}
There are planar shifts of finite type $X,Y$ and an integer $\lambda>1$ such that $X\times Y$ is conjugate to a full shift on $\lambda^2$ symbols and
\[
 |\Fix_{m,n}(X)|=|\Fix_{m,n}(Y)|=\lambda^{mn}
 \qquad(m,n\ge1).
\]
For every $a,b\ge1$ and every finite nonempty alphabet $C$, the subshift $X^{[a,b]}\times\F_C$ is not conjugate to any full shift.
\end{restatable}

In particular, counting points on rectangular tori gives exactly the answer one would expect from two full shifts on $\lambda$ symbols. Cutting the torus open in one direction changes the question. We may now prescribe a word on each boundary and ask how many fillings have a given vertical period. For our example the count factors into a function of each word separately. The obstruction lies in how these functions depend on the period. A conjugacy to a full shift would give a factorization valid for all periods, with each factor the trace of a product of rational matrices of fixed size. In our construction the two factors are reduced traces in a quaternion algebra which splits over $\R$ and is a division algebra over $\Q$. The public repository \url{https://github.com/FireflySentinel/wp-open-math-problem-llm-experiment/tree/main/reversible-cellular-automata} contains a Lean formalization of the proof and the latest version of this manuscript.

\section{Planar subshifts and periodic points}\label{sec:planar}

All alphabets are finite and nonempty. A \emph{subshift} is a closed translation-invariant subset of a full shift, with the product topology. It is of \emph{finite type} if it can be specified by forbidding finitely many patterns and their translates. We write $X\simeq Y$ for conjugacy. A conjugacy has radius at most $r$ if both local rules at the origin use only the box $[-r,r]^d$.

For positive integers $\nn=(n_1,\ldots,n_d)$ let $D_{\nn}=\prod_i[0,n_i)$ and write $\nn u=(n_1u_1,\ldots,n_du_d)$. Grouping amounts to the bijection
\[
 \beta_{\nn}\colon A^{\Z^d}\longrightarrow (A^{D_{\nn}})^{\Z^d},
 \qquad (\beta_{\nn}w)(u)_v=w(\nn u+v),\quad v\in D_{\nn}.
\]
We use $X^{[\nn]}=\beta_{\nn}X$ and $G^{[\nn]}=\beta_{\nn}G\beta_{\nn}^{-1}$ for a subshift and a map, respectively. Grouping preserves products and conjugacies, and successive groupings multiply the side lengths.

Let $I$ be a set of labels and let $\M=(M_{st})_{s,t\in I}$ be a family of strictly positive integer matrices indexed by a common set of states $J$. We associate to $\M$ a planar shift $X(\M)$. In each column we place a bi-infinite sequence of labels. In the gap between adjacent columns we draw an upward path. At a height where the two labels are $s,t$, in that order, there are $M_{st}[p,q]$ edges from state $p$ to state $q$ at the next height. We store the path in the column to its left. Thus a symbol at $(c,y)$ consists of a label $s_{c,y}$, a state $p_{c,y}$ and an edge number $k_{c,y}$ subject to
\begin{equation}\label{eq:gap}
 0\le k_{c,y}<M_{s_{c,y}\,s_{c+1,y}}[p_{c,y},p_{c,y+1}].
\end{equation}
This is a shift of finite type, since the largest matrix entry bounds the edge numbers and the rule uses just three sites. Given all the labels, paths in different gaps can be chosen independently.

For a fixed vertical period $n$, the label sequence in a column is described by a word $\uu\in I^n$. The matrix
\begin{equation}\label{eq:Z}
 Z_n[\uu,\vv]=\Tr(M_{u_0v_0}\cdots M_{u_{n-1}v_{n-1}})
 \qquad(\uu,\vv\in I^n)
\end{equation}
counts the possible paths between two such columns. Indeed, the trace counts closed walks with their initial height specified. We count all configurations fixed by the indicated translation, including those of smaller least period.

\begin{lemma}\label{lem:counts}
Put $H=\sum_{s\in I}M_{ss}$. Then $\Tr Z_n=\Tr(H^n)$ and
\[
 |\Fix_{m,n}(X(\M))|=\Tr(Z_n^m).
\]
If $H$ and all the $Z_n$ have rank one and $\lambda=\Tr H$, the number of fillings of $m$ successive gaps of vertical period $n$ with prescribed outer label words $\uu,\vv$ is
\[
 \lambda^{n(m-1)}Z_n[\uu,\vv].
\]
In particular, $|\Fix_{m,n}(X(\M))|=\lambda^{mn}$.
\end{lemma}
\begin{proof}
Expanding $H^n$ and taking the trace gives the first identity. Summing over the $m-1$ interior words counts the fillings by $(Z_n^m)[\uu,\vv]$. Identifying the two ends and summing over their common word gives the torus count. For a rank-one matrix $A$ we have $A^m=(\Tr A)^{m-1}A$. Applying this first to $H$ and then to $Z_n$ gives both remaining assertions.
\end{proof}

\section{A trace obstruction to conjugacy}\label{sec:strip}

We first ask what restrictions a conjugacy to a full shift places on $Z_n$ as $n$ varies. Rank one gives a factorization of each $Z_n$ separately. Locality of the conjugacy would give a single pair of families of matrices for all periods.

\begin{lemma}\label{lem:twoends}
Suppose that $H$ and all $Z_n$ have rank one. If $X(\M)^{[a,b]}\times\F_C\simeq\F_B$, there are two families of square matrices $P_\xi,Q_\xi$ over $\Q$, indexed by $\xi\in I^b$, such that for all $n\ge1$,
\begin{equation}\label{eq:ends}
 Z_{bn}[\xi_1\cdots\xi_n,\eta_1\cdots\eta_n]
 =\Tr(P_{\xi_1}\cdots P_{\xi_n})\,\Tr(Q_{\eta_1}\cdots Q_{\eta_n}).
\end{equation}
Here the words on the left are concatenations of blocks of length $b$.
\end{lemma}

\begin{proof}
Let $\Psi$ be the conjugacy, of radius at most $r\ge1$, and put $W=2r+1$. We distinguish the original \emph{fine} lattice from the \emph{coarse} lattice on which $\Psi$ acts. Take a constant background $z^0$ with a fixed label, a fixed state, edge number zero, and a fixed symbol of $C$. Strict positivity of the matrices makes this possible for any choice of label and state.

Consider configurations of coarse vertical period $n$ which agree with $z^0$ outside the coarse columns $[0,W)$, with one exception. In fine column $aW$ prescribe the label word $\vv=\eta_1\cdots\eta_n$ in place of the background labels. Also prescribe $\uu=\xi_1\cdots\xi_n$ in fine column $0$, leaving its states and edges free. A path stored outside $[0,aW)$ with the background states and edge numbers remains admissible regardless of the prescribed labels. There are $aW$ gaps to fill and $Wn$ free symbols on the $C$ track. Hence \Cref{lem:counts} gives the number of configurations as
\begin{equation}\label{eq:strip-count}
 \bigl(|C|^W\lambda^{b(aW-1)}\bigr)^n Z_{bn}[\uu,\vv],
 \qquad \lambda=\Tr H.
\end{equation}

In the image under $\Psi$, the configuration agrees with $w^0=\Psi(z^0)$ outside $[-r,W+r]$. Within that interval we may choose any $n$-periodic array over $B$ whose inverse image satisfies the prescribed conditions. The choices on the two intervals
\[
 [-r,r]\qquad\text{and}\qquad [W-r,W+r]
\]
are independent. Indeed, the conditions on coarse columns $x\le0$ involve only image columns $x\le r$, and those on $x\ge W$ involve only image columns $x\ge W-r=r+1$. Outside $[-2r,W+2r]$ the inverse image is already forced to be the background. The two intervals are adjacent and exhaust the unknown columns, as illustrated in \Cref{fig:strip}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.84cm,y=.72cm, font=\small]
 \foreach \i in {-4,...,9}{
   \ifnum\i<0 \fill[black!10] (\i,2) rectangle +(1,1);\fi
   \ifnum\i>4 \fill[black!10] (\i,2) rectangle +(1,1);\fi
   \ifnum\i<-2 \fill[black!10] (\i,0) rectangle +(1,1);\fi
   \ifnum\i>7 \fill[black!10] (\i,0) rectangle +(1,1);\fi
   \draw[thin,black!50] (\i,2) rectangle +(1,1);
   \draw[thin,black!50] (\i,0) rectangle +(1,1);
 }
 \draw[thick] (0,2) rectangle (1,3) (5,2) rectangle (6,3);
 \node at (.5,2.5) {$\xi_j$};
 \node at (5.5,2.5) {$\eta_j$};
 \foreach \i in {-2,0,2,3,5,7} \node at (\i+.5,3.35) {$\i$};
 \foreach \i in {-2,3,8} \draw[dashed] (\i,1)--(\i,2);
 \fill[white] (-2,0) rectangle (8,1);
 \draw[thick] (-2,0) rectangle (3,1) (3,0) rectangle (8,1);
 \node at (.5,.5) {left strip};
 \node at (5.5,.5) {right strip};
 \node[anchor=east] at (-4.05,2.5) {$z$};
 \node[anchor=east] at (-4.05,.5) {$\Psi(z)$};
 \draw[->,>=stealth,semithick] (0,2)--(-2,1);
 \draw[->,>=stealth,semithick] (1,2)--(3,1);
 \draw[->,>=stealth,semithick] (5,2)--(3,1);
 \draw[->,>=stealth,semithick] (6,2)--(8,1);
\end{tikzpicture}
\caption{One coarse row for $r=2$ and $W=5$. Shading denotes the fixed background, with the indicated change of labels in column $5$. The arrows delimit the columns read by the inverse rule at the two prescribed words.}
\label{fig:strip}
\end{figure}

A row of the left strip is an element of $E=B^{2r+1}$. To test the conditions on the left in row $j$ we need only the $2r+1$ consecutive rows centred at $j$ and the word $\xi_j$, with indices read cyclically. Form a matrix $P'_\xi$ on $E^{2r}$ by placing an edge from the prefix to the suffix of length $2r$ of every $(2r+1)$-tuple passing this test for $\xi$. Closed walks reading $\xi_1,\ldots,\xi_n$ are in bijection with the permitted periodic fillings. Overlap of consecutive windows recovers the entire periodic sequence of rows, even when $n<2r+1$. The left count is therefore $\Tr(P'_{\xi_1}\cdots P'_{\xi_n})$. The right strip gives matrices $Q_\eta$ in exactly the same way, using the conditions on columns $x\ge W$. Their two traces multiply to~\eqref{eq:strip-count}. Dividing each $P'_\xi$ by $|C|^W\lambda^{b(aW-1)}$ proves the assertion.
\end{proof}

The distinction between a product of scalar functions and the two traces in \Cref{lem:twoends} is already visible in a four-dimensional algebra. We give the linear algebra argument in a slightly more general form. For $x,y$ in an algebra $D$ over $\Q$ write
\[
 [x,y]\colon D\longrightarrow D,\qquad z\longmapsto xzy.
\]

\begin{lemma}\label{lem:division}
Let $D$ be a division algebra of finite dimension $d>1$ over $\Q$. There are no $\Q$-linear maps $P\colon D\to\End(U)$ and $Q\colon D\to\End(V)$ on finite-dimensional rational vector spaces for which
\begin{equation}\label{eq:split}
 \Tr(P(x_1)\cdots P(x_n))\,\Tr(Q(y_1)\cdots Q(y_n))
 =\Tr[x_1\cdots x_n,y_n\cdots y_1]
\end{equation}
for every $n\ge1$ and all $x_i,y_i\in D$.
\end{lemma}

\begin{proof}
If $\Tr(A^n)=d$ for every $n\ge1$, then
\[
 \det(1-tA)=\exp\left(-\sum_{n\ge1}\Tr(A^n)t^n/n\right)=(1-t)^d.
\]
Thus the image of every sufficiently high power of $A$ has dimension $d$, the total multiplicity of its nonzero eigenvalues.

Suppose that~\eqref{eq:split} holds and put $P_0=P(1)$, $Q_0=Q(1)$. Taking all arguments equal to $1$ gives $\Tr((P_0\otimes Q_0)^n)=d$. Choose $k$ large enough that the images $U_0=\im P_0^k$ and $V_0=\im Q_0^k$ have stabilized. It follows that
\begin{equation}\label{eq:dimensions}
 \dim U_0\cdot\dim V_0=d.
\end{equation}
Now fix $x\ne0$ and consider
\[
 A_x=\bigl(P_0^k P(x)P_0^k P(x^{-1})\bigr)\otimes Q_0^{2k+2}.
\]
Every power $A_x^n$ has trace $d$ by~\eqref{eq:split}, since the corresponding word in $D$ has product $1$. Consequently
\[
 d\le\rank A_x
 \le \dim\bigl(P_0^kP(x)U_0\bigr)\cdot\dim V_0
 \le d .
\]
Hence $P_0^kP(x)$ maps $U_0$ bijectively onto itself for every nonzero $x$. For any fixed $0\ne u\in U_0$ the linear map $x\mapsto P_0^kP(x)u$ embeds $D$ into $U_0$. Thus $\dim U_0\ge d$. Interchanging the roles of the two spaces gives $\dim V_0\ge d$, since the reverse word with $x$ and $x^{-1}$ also has product $1$. This contradicts~\eqref{eq:dimensions}.
\end{proof}

\begin{example}\label{ex:split}
For $D=M_2(\Q)$, the trace of $[x,y]$ on the four-dimensional space of matrices is $\Tr(x)\Tr(y)$, as one sees on the matrix units. The maps $P(x)=x$ and $Q(y)=y^{\mathsf T}$ then satisfy~\eqref{eq:split}. The transpose accounts for the order of right multiplication.
\end{example}

\begin{proposition}\label{prop:obstruction}
Let $D$ be a quaternion division algebra over $\Q$ which splits over $\R$, and let $(a_s)_{s\in I}$ and $(b_s)_{s\in I}$ be two rational bases of $D$. Suppose the matrices $M_{st}$ of the operators $\kappa[a_s,b_t]$ in a common basis have strictly positive integer entries, where $\kappa\in\Q_{>0}$, and $H=\sum_s M_{ss}$ has rank one. Then $X(\M)$ has $(\Tr H)^{mn}$ points fixed by the two rectangular periods $m,n$. For every $a,b\ge1$ and every $C$, the shift $X(\M)^{[a,b]}\times\F_C$ is not conjugate to a full shift.
\end{proposition}

\begin{proof}
Let $\tau$ denote the reduced trace on $D$, i.e., the matrix trace after identifying $D\otimes_{\Q}\R$ with $M_2(\R)$. By the computation of \Cref{ex:split},
\begin{equation}\label{eq:reduced}
 Z_n[\uu,\vv]=\kappa^n\Tr[a_{u_0}\cdots a_{u_{n-1}},b_{v_{n-1}}\cdots b_{v_0}]
 =\kappa^n\tau(a_{u_0}\cdots a_{u_{n-1}})\,\tau(b_{v_{n-1}}\cdots b_{v_0}).
\end{equation}
Thus $Z_n$ has rank one, and \Cref{lem:counts} gives the asserted periodic point count.

Suppose a conjugacy exists. For $\xi\in I^b$ write
\[
 A_\xi=a_{\xi_0}\cdots a_{\xi_{b-1}},\qquad
 B_\xi=b_{\xi_{b-1}}\cdots b_{\xi_0}.
\]
Fix the last $b-1$ letters and let the first vary. The four elements $A_\xi$ so obtained are a basis, since we have multiplied a basis on the right by an invertible element. Likewise the corresponding $B_\xi$ are a basis by left multiplication. On these bases prescribe
\[
 P(A_\xi)=\kappa^{-b}P_\xi,\qquad Q(B_\xi)=Q_\xi,
\]
using \Cref{lem:twoends}, and extend linearly over $\Q$. Comparing~\eqref{eq:ends} and~\eqref{eq:reduced} gives~\eqref{eq:split} on tuples of basis elements, hence on all tuples by multilinearity. This contradicts \Cref{lem:division}.
\end{proof}

\section{Two direct factors of a full shift}\label{sec:product}

We next explain why the same left and right multiplications which obstruct a conjugacy for $X$ permit a conjugacy for $X\times Y$. Let $X=X(\M)$ and let $Y$ be defined by reversing the order of the two labels in~\eqref{eq:gap}. In a gap with labels $(s,u)$ in the left column and $(t,v)$ in the right column the joint transition matrix is
\[
 M_{st}\otimes M_{vu}.
\]
In order to make the columns independent we want to replace this by a tensor product in which one matrix depends on $s,u$ and the other on $v,t$. A change of basis alone would say little about the paths in the two graphs. The following factorization gives a bijection on paths.

\begin{lemma}\label{lem:product}
Suppose that $H=\sum_s M_{ss}$ has rank one and trace $\lambda$. Suppose further that there are positive integer matrices $N_{st}$, a nonsingular positive integer matrix $U$, and positive integer matrices $V_{stuv}$ satisfying
\begin{equation}\label{eq:exchange}
 V_{stuv}U=M_{st}\otimes M_{vu},\qquad
 UV_{stuv}=N_{su}\otimes N_{vt}
 \qquad(s,t,u,v\in I).
\end{equation}
Then $X\times Y\simeq\F_T$ with $|T|=\lambda^2$. The conjugacy $\Phi$ and its inverse use, respectively, the windows
\[
 [-1,1]\times[-2,1]\qquad\text{and}\qquad [0,1]\times[0,2].
\]
\end{lemma}

\begin{proof}
An edge of a product $AB$ is a pair of consecutive edges, the first in $A$ and the second in $B$, with the intermediate vertex recorded. An edge of $A\otimes B$ is a pair of simultaneous edges. We use lexicographic order throughout, starting at zero, ordering consecutive pairs first by their intermediate vertex.

In a fixed gap write $V_y=V_{stuv}$ for the labels at height $y$. By the first identity in~\eqref{eq:exchange}, each joint path with states $p_y$ can be written uniquely as
\[
 \cdots\xrightarrow{V_{y-1}}q_{y-1}
 \xrightarrow{U}p_y\xrightarrow{V_y}q_y
 \xrightarrow{U}p_{y+1}\xrightarrow{V_{y+1}}\cdots .
\]
Read this same path from $q_{y-1}$ to $q_y$. The paired edges now belong to $UV_y$, since $U$ is independent of the labels. Conversely, separating these edges and pairing the $V_y$ edge with the following $U$ edge recovers the original path. In both directions we keep all labels in place.

By the second identity in~\eqref{eq:exchange}, the new path has one component governed by $N_{su}$ and one by $N_{vt}$. Assign the first to the left column and the second to the right column. A column with labels $(s,u)$ thus carries a pair of edges, one from the gap on its right and one from the gap on its left, governed by $N_{su}$ and $N_{us}$, respectively. Including the choice of labels in the edge gives each column the adjacency matrix
\[
 \Gamma=\sum_{s,u}N_{su}\otimes N_{us}
        =U(H\otimes H)U^{-1}.
\]
For the second equality take $t=s$ and $v=u$ in~\eqref{eq:exchange} and sum. The columns may now be chosen independently. Indeed, each edge specifies its own labels, and the two paths assigned to the same gap can always be paired back together.

It remains to describe the edge shift of $\Gamma$. This positive matrix has rank one and trace $\lambda^2$. Write $\Gamma[p,q]=o_p i_q$, where $o_p$ is the greatest common divisor of row $p$ and $i$ is the primitive integer vector in the direction of the rows. An edge from $p$ to $q$ has a unique number $\ell i_q+j$, with $0\le\ell<o_p$ and $0\le j<i_q$. Keep $\ell$ at the initial vertex and $j$ at the terminal vertex. A vertex together with its outgoing and incoming numbers is now a freely chosen letter of
\[
 T=\{(p,\ell,j):0\le\ell<o_p,\ 0\le j<i_p\},
 \qquad |T|=\sum_p o_pi_p=\lambda^2.
\]
Two consecutive letters recover the edge between them.

Place the initial vertex of the $UV_y$ edge at height $y$. To encode at height $0$ we need the column edges at heights $-1,0$ in the two adjacent gaps. These use the original steps at $-2,-1,0$, including their endpoints at height $1$. To decode the original step at height $0$ in the gap on the right, we need the recoded edges at $0,1$ in the two columns of that gap, hence the letters at heights $0,1,2$. This gives the stated windows. All the correspondences commute with translations.
\end{proof}

We now construct the matrices for \Cref{prop:obstruction} and \Cref{lem:product}. Over $M_2(\R)$, interchanging the two column indices of a pair of matrices interchanges the right multipliers. The operation is defined over $\Q$ even when the individual two-dimensional representations are not.

Put $h=2^{-25}$, $\delta=h^2$, $\theta=1-\delta$, and let $D$ have rational basis $1,i,j,k$ with
\[
 i^2=\theta,\qquad j^2=-1,\qquad ij=k=-ji .
\]
The norm of $x=x_0+x_1i+x_2j+x_3k$ is
\[
 x\bar x=x_0^2+x_2^2-\theta(x_1^2+x_3^2),
 \qquad \bar x=x_0-x_1i-x_2j-x_3k.
\]
Since $2^{50}-1\equiv3\pmod 9$, the $3$-adic valuation of $\theta$ is one. A nonzero sum of two rational squares has even $3$-adic valuation, as is seen by removing the common power of $3$ and reducing modulo $3$. Consequently $x\bar x=0$ implies $x=0$ and $D$ is a division algebra. Over $\R$ the assignments
\[
 i\longmapsto\begin{pmatrix}\sqrt\theta&0\\0&-\sqrt\theta\end{pmatrix},
 \qquad j\longmapsto\begin{pmatrix}0&-1\\1&0\end{pmatrix}
\]
give a basis of $M_2(\R)$ together with the identity and their product. Thus $D$ splits over $\R$, and $\tau(x)=2x_0$.

For any basis $(f_s)$ of $D$ write $(f_s^*)$ for its dual with respect to $\tau(xy)$. The tensor
\[
 \Omega=\sum_s f_s\otimes f_s^*
 =\tfrac12(1\otimes1+\theta^{-1}i\otimes i-j\otimes j+\theta^{-1}k\otimes k)
\]
is independent of the basis, being the tensor of the identity under the trace pairing. In matrix units over $\R$ it is $\sum_{p,q}E_{pq}\otimes E_{qp}$, which interchanges the factors of $\R^2\otimes\R^2$. In particular,
\begin{equation}\label{eq:omega}
 \Omega^2=1,\qquad (b\otimes c)\Omega=\Omega(c\otimes b),\qquad
 \sum_s f_s x f_s^*=\tau(x)1 .
\end{equation}
The last equality follows by summing $E_{pq}xE_{qp}$. If $S$ denotes right multiplication by $\Omega$ on $D\otimes D$, then
\begin{equation}\label{eq:swap}
 S([a,b]\otimes[c,d])S^{-1}=[a,d]\otimes[c,b].
\end{equation}

There is also a natural choice of the two bases required in \Cref{prop:obstruction}. Take $e=1+i$. For any basis $(a_s)$ set $b_s=4e a_s^*e$. Since $e$ is invertible, $(b_s)$ is a basis as well. By~\eqref{eq:omega} we have
\begin{equation}\label{eq:rankone}
 \sum_s a_s x b_s=4\sum_s a_s(xe)a_s^*e=4\tau(xe)e .
\end{equation}
This map has rank one and trace $4\tau(e^2)=8(1+\theta)$.

We choose the basis so that both $a_s$ and $b_s$ are close to $e$. The reason is that at $\theta=1$ the element $e$ would be twice a rank-one projection, with $eDe$ one-dimensional. For our value of $\theta$, multiplication on the left and right by elements close to $e$ will send the basis vectors below close to positive multiples of $e$.

Let $I=\{-1,1\}^2$ in lexicographic order. For $s=(\epsilon,\nu)\in I$ and $\rho>0$ rational put
\[
 z_s(\rho)=e+\rho(\epsilon i+\nu j+\epsilon\nu k),
 \qquad J_\rho=(z_s(\rho))_{s\in I},
\]
where $J_\rho$ has the indicated columns in the basis $1,i,j,k$. Summing over the two signs gives the inverse
\begin{equation}\label{eq:coordinates}
 (J_\rho^{-1}x)_s=\frac14\left(x_0+
 \frac{\epsilon(x_1-x_0)+\nu x_2+\epsilon\nu x_3}{\rho}\right).
\end{equation}
With $a_s=z_s(h)$, the $s$-coordinate in~\eqref{eq:coordinates} at $\rho=h$ is $\tau(a_s^*x)$. Comparing coefficients yields
\[
 a_s^*=\frac18\left(1+\frac{\epsilon(\theta^{-1}i-1)-\nu j+\theta^{-1}\epsilon\nu k}{h}\right).
\]
Consequently
\[
 b_s=4e a_s^* e
 =e-\frac{\delta}{2}+\frac h2\left(
 \epsilon(1+\theta^{-1}i)-\nu j+\theta^{-1}\epsilon\nu k\right).
\]
Here we used $eie=2\theta+(1+\theta)i$, $eje=\delta j$ and $eke=\delta k$.

We will use two bases for the paths, a basis close to $e$ before the change of edges and a more widely spaced one afterwards. Set $\gamma=2^{-7}$ and write
\begin{align*}
 K_{st}&=J_\gamma^{-1}[a_s,b_t]J_\gamma,
 & N^0_{st}&=J_1^{-1}[a_s,b_t]J_1,\\
 R&=(J_1^{-1})^{\otimes2}S J_\gamma^{\otimes2},
 & D_{stuv}&=R^{-1}(N^0_{su}\otimes N^0_{vt}).
\end{align*}
In these coordinates~\eqref{eq:swap} gives
\begin{equation}\label{eq:DR}
 D_{stuv}R=K_{st}\otimes K_{vu},
 \qquad RD_{stuv}=N^0_{su}\otimes N^0_{vt}.
\end{equation}

\begin{lemma}\label{lem:positive}
All entries of $K_{st},N^0_{st},R$ and $D_{stuv}$ are strictly positive.
\end{lemma}

\begin{proof}
Use the sum of the absolute values of the coefficients in the quaternion basis and in its tensor square as norms. They are submultiplicative since a product of two basis elements is a basis element times a scalar of absolute value at most one. By~\eqref{eq:coordinates} the coordinates of $J_\rho^{-1}e$ all equal $1/4$, and
\[
 \|J_\rho^{-1}x\|_\infty\le c_\rho\|x\|,
 \qquad c_\rho=(1+\rho^{-1})/4.
\]

For $\rho=\gamma,1$ take $z=z_{(\epsilon,\nu)}(\rho)$ and put $m=4+2\rho\epsilon\ge2$. We have
\[
 eze-me=-\delta(3+i)-\rho\epsilon\delta(2+i)
               +\rho\delta(\nu j+\epsilon\nu k).
\]
Since $\|a_s-e\|,\|b_t-e\|\le3h$, $\|e\|=2$ and $\|z\|\le5$, we obtain
\begin{equation}\label{eq:near}
 \left\|m^{-1}a_s z b_t-e\right\|
 \le \frac{9\delta+60h+45h^2}{2}<10^{-6}.
\end{equation}
As $c_\rho\le129/4$, all coordinates of $m^{-1}a_s z b_t$ in the basis $J_\rho$ are positive. This proves the assertion for $K_{st}$ and $N^0_{st}$.

For the two remaining matrices we estimate the effect of $S$ near $e\otimes e$. The identities $ei=e-\delta$ and $ek=ej-\delta j$ give
\[
 2\bigl(S(e\otimes e)-e\otimes e\bigr)
 =\theta^{-1}(e-\delta)^{\otimes2}-e^{\otimes2}
  +\theta^{-1}(ej-\delta j)^{\otimes2}-(ej)^{\otimes2}.
\]
Each difference has norm at most $(8\delta+\delta^2)/\theta$, by expansion and $\|ej\|=2$. Also $\|\Omega\|=1+\theta^{-1}<2.01$. If $\|x-e\|,\|y-e\|\le w$, then $\|x\otimes y-e\otimes e\|\le4w+w^2$. Thus every coordinate of $(J_\rho^{-1})^{\otimes2}S(x\otimes y)$ differs from $1/16$ by at most
\begin{equation}\label{eq:error}
 c_\rho^2\bigl(9\delta+2.01(4w+w^2)\bigr).
\end{equation}
For $R$ the input vectors are columns of $J_\gamma$. Taking $w=3\gamma$ and $\rho=1$ makes~\eqref{eq:error} less than $0.05$.

Finally, $S^{-1}=S$ gives
\[
 D_{stuv}=(J_\gamma^{-1})^{\otimes2}S
 \bigl([a_s,b_u]J_1\otimes [a_v,b_t]J_1\bigr).
\]
After dividing each input vector by its positive scalar $m$ from~\eqref{eq:near}, we can take $w=10^{-6}$ and $\rho=\gamma$. The bound in~\eqref{eq:error} is then less than $0.01$. Both bounds are smaller than $1/16$.
\end{proof}

\Needspace{12\baselineskip}
\mainFactors*
\begin{proof}
Let $L$ be the least common denominator of all entries of $K_{st}$, $N^0_{st}$, $R$ and $R^{-1}$. Put
\[
 M_{st}=L^2K_{st},\qquad N_{st}=L^2N^0_{st},\qquad
 U=LR,\qquad V_{stuv}=L^3D_{stuv}.
\]
These matrices are integral, since $L^3D_{stuv}=(LR^{-1})(LN^0_{su}\otimes LN^0_{vt})$. They are positive by \Cref{lem:positive}, and~\eqref{eq:DR} gives precisely~\eqref{eq:exchange}. By~\eqref{eq:rankone} the matrix $H$ has rank one and trace
\[
 \lambda=8L^2(1+\theta).
\]
For $X=X(\M)$, \Cref{prop:obstruction} applies with $\kappa=L^2$. Reversing the labels in the definition of $Y$ transposes each $Z_n$, so the two shifts have equal rectangular periodic point counts. Finally \Cref{lem:product} gives the required conjugacy $\Phi\colon X\times Y\to\F_T$.
\end{proof}

For these bases the common denominator is $L=2^{134}(2^{50}-1)$. The accompanying program \texttt{verify\_revca.py} computes $L$ and the matrices by rational arithmetic. It implements $\Phi$ and $\Phi^{-1}$ with the ordering of edges in \Cref{lem:product}.

\section{Counterexample to the Toffoli--Margolus conjecture}\label{sec:ca}

We return to the automaton~\eqref{eq:rule}. A map $G$ on $A^{\Z^3}$ is a cellular automaton if there is a finite neighbourhood $\mathcal N\subset\Z^3$ and a map $g\colon A^{\mathcal N}\to A$ such that $(Gw)(u)=g((w(u+v))_{v\in\mathcal N})$. For a reversible cellular automaton we call $r$ a bound on the \emph{vertical radius} if both $G$ and $G^{-1}$ admit neighbourhoods contained in $\Z^2\times[-r,r]$.

For clarity we spell out the operations allowed after grouping. A partial shift is given by a bijection $\chi\colon A\to\prod_i A_i$ and a displacement $v_i\in\Z^3$ for each factor, called a track. Its rule is
\[
 \chi_i((Gw)(u))=\chi_i(w(u+v_i)).
\]
For a block permutation take a period vector $\mathbf m$ with positive integer entries and any finite set $D$ whose translates $D+\mathbf m u$, $u\in\Z^3$, partition $\Z^3$. Apply one permutation of $A^D$ simultaneously on all translates, identifying each with $D$ by translation. In particular, the block need not be rectangular. For $D=\{0\}$ we call the operation a \emph{cellwise permutation}.

\begin{lemma}\label{lem:group}
If $G$ is locally reversible, some grouping $G^{[\nn]}$ is a finite composition of cellwise permutations and partial shifts.
\end{lemma}

\begin{proof}
Start with a decomposition after grouping and group again by a common componentwise multiple $\mathbf l$ of all block periods. Under this further grouping, track $i$ splits into tracks indexed by residues $\rho\in D_{\mathbf l}$. Write $\rho+v_i=\mathbf l q+\rho'$ with $\rho'\in D_{\mathbf l}$. The new output track $(i,\rho)$ reads input track $(i,\rho')$ at displacement $q$. Since $\rho\mapsto\rho'$ is a permutation for each $i$, this is a partial shift followed by a cellwise permutation.

For a block permutation of period $\mathbf m$, the union of the blocks $D+t$ with $t\in\mathbf m\Z^3\cap D_{\mathbf l}$ is another fundamental domain for $\mathbf l\Z^3$. Indeed, every lattice site is uniquely $d+\mathbf m u$ and the block origin $\mathbf m u$ is uniquely $t+\mathbf l v$ with $t$ as above. Changing from $D_{\mathbf l}$ to this fundamental domain amounts to a partial shift, since it replaces each residue representative $\rho$ by $\rho+\mathbf l q_\rho$. In the new domain all the block permutations act within a single grouped cell. Changing back proves the lemma.
\end{proof}

Write $w_J$ for the layers of $w$ with heights in $J$. For $r\ge1$ bounding the vertical radius of $G$ we consider the planar subshift
\begin{equation}\label{eq:slab}
 \Sl_r(G)=\{(w_{[0,2r)},(Gw)_{[-r,r)}): w\in A^{\Z^3}\}.
\end{equation}
It is compact as a continuous image of the full shift and is invariant under horizontal translations. The two intervals in~\eqref{eq:slab} may be translated together without changing the subshift. We use the following form of the cutting argument of Kari~\cite[pp.~56, 60]{Kar96}.

\begin{lemma}\label{lem:compose}
If $G$ and $H$ have vertical radius at most $r$, then
\[
 \Sl_{2r}(HG)\simeq\Sl_r(G)\times\Sl_r(H).
\]
\end{lemma}

\begin{proof}
Write $u=Gw$ and $v=Hu$. The data on the left are $w_{[0,4r)}$ and $v_{[-2r,2r)}$. Applying $G$ to the former determines $u_{[r,3r)}$, and applying $H^{-1}$ to the latter determines $u_{[-r,r)}$. Thus we can read off the two pairs
\[
 \bigl(w_{[2r,4r)},u_{[r,3r)}\bigr)
 \quad\text{and}\quad
 \bigl(u_{[-r,r)},v_{[-2r,0)}\bigr).
\]
These are translates of the data defining $\Sl_r(G)$ and $\Sl_r(H)$, respectively (see \Cref{fig:slabs}). Conversely the two middle intervals together give $u_{[-r,3r)}$, from which $G^{-1}$ recovers $w_{[0,2r)}$ and $H$ recovers $v_{[0,2r)}$. All these maps are local in the horizontal coordinates.

To see that the two pairs can be chosen independently, take configurations $u^+$ and $u^-$ realizing the first and second pair, respectively, in the middle layer of the composition. Form $u$ from $u^-$ below height $r$ and $u^+$ at and above height $r$. Then $G^{-1}u$ on $[2r,4r)$ reads only $u^+$, and $Hu$ on $[-2r,0)$ reads only $u^-$. Thus the given pairs occur together, proving surjectivity.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.8cm,y=.85cm,font=\small]
 \foreach \x/\a in {-2/{-2r},-1/{-r},0/{0},1/{r},2/{2r},3/{3r},4/{4r}}{
  \draw[black!45,dashed] (\x,-.04)--(\x,3.05);
  \node at (\x,3.35) {$\a$};
 }
 \foreach \y/\a in {2/{w},1/{u=Gw},0/{v=Hu}}
  \node[anchor=east] at (-2.12,\y+.35) {$\a$};
 \foreach \x/\y/\tone in {0/2/0,2/2/32,-1/1/10,1/1/32,-2/0/10,0/0/0}
  \draw[fill=black!\tone] (\x,\y) rectangle +(2,.7);
 \node at (3,2.35) {$w_{[2r,4r)}$};
 \node at (2,1.35) {$u_{[r,3r)}$};
 \node at (0,1.35) {$u_{[-r,r)}$};
 \node at (-1,.35) {$v_{[-2r,0)}$};
\end{tikzpicture}
\caption{Heights in the three configurations. The two outer rows give the slabs for $HG$. Cutting $u$ at height $r$ gives the slabs for $G$ (dark) and $H$ (light). The unshaded intervals are recovered from $u$.}
\label{fig:slabs}
\end{figure}

\begin{proposition}\label{prop:slab}
If $G$ is locally reversible, then $\Sl_r(G^{[\nn]})$ is conjugate to a planar full shift for some $\nn$ and $r\ge1$.
\end{proposition}

\begin{proof}
For a cellwise permutation the data in~\eqref{eq:slab} are equivalent to the unrestricted input on $[-r,2r)$. For a partial shift write $v_i=(h_i,t_i)$ with $h_i\in\Z^2$. Undoing the horizontal translation by $h_i$ on track $i$ of the output leaves precisely the input on that track at heights
\[
 [0,2r)\cup[t_i-r,t_i+r).
\]
Repeated symbols carry no further information. All these track layers can be chosen independently, giving a planar full shift.

By \Cref{lem:group}, after grouping we have a composition of such maps. Insert identity maps to make their number $2^k$ and choose a common radius bound $s\ge1$. Apply \Cref{lem:compose} to consecutive pairs, then to consecutive pairs of their products, doubling the bound at each stage. The result for $r=2^ks$ is a finite product of full shifts.
\end{proof}

\Needspace{21\baselineskip}
\mainCA*
\begin{proof}
Use the conjugacy $\Phi$ constructed in the proof of \Cref{thm:factors} in~\eqref{eq:rule}. Replacing $y_{z+1}$ by $y_{z-1}$ gives a two-sided inverse. The horizontal neighbourhood of each rule is the sum of the two windows in \Cref{lem:product}, namely $[-1,2]\times[-2,3]$. The forward rule reads layers $0,1$ and the inverse reads layers $-1,0$ relative to the site being updated.

Fix a grouping $\nn=(a,b,c)$ and $r\ge1$. The grouped map and its inverse still have vertical radius at most one, since adjacent fine layers lie in the same or neighbouring coarse layers. Put $p=rc$. Ungrouping vertically, the slabs of $\Sl_r(F^{[\nn]})$ contain the inputs at heights $[0,2p)$ and the outputs at heights $[-p,p)$, still grouped horizontally by $(a,b)$. Applying $\Phi^{-1}$ in each layer gives
\[
 \begin{array}{c|cc}
       & \text{indices of }x_z & \text{indices of }y_z\\ \hline
 \text{input}  &[0,2p) &[0,2p)\\
 \text{output} &[-p,p) &[1-p,1+p)
 \end{array}
\]
and hence, on removing repetitions, all $x_z$ for $-p\le z<2p$ and all $y_z$ for $1-p\le z<2p$. These components are independent since $\Phi$ is a conjugacy from the entire product. Pairing $x_z$ with $y_z$ for every common index leaves just $x_{-p}$ unpaired. Consequently
\[
 \Sl_r(F^{[a,b,c]})\simeq X^{[a,b]}\times\F_{T^{ab(3p-1)}} .
\]
By \Cref{thm:factors} this is never conjugate to a full shift, contrary to \Cref{prop:slab} if $F$ were locally reversible.
\end{proof}

The function \texttt{local\_rule} implements both updates.

\subsection*{AI Declaration}
The construction and proof were discovered by OpenAI's GPT-6.3 Astra under the substantial direction of the author. The manuscript and the Lean formalization were written by Anthropic's Claude Opus~5.5. The author takes full responsibility for the content.

\begingroup
\small
\bibliographystyle{alpha}
\bibliography{revca}
\endgroup
\end{document}